\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Thibault Mansuy},pdftitle={A constructive characterization of extremal trees for domination and identifying codes},pdfkeywords={identifying codes, domination, trees, finite algebra}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newcommand{\id}{\gamma_{\mathrm{ID}}}
\newcommand{\del}{\delta}
\newcommand{\att}{\operatorname{Att}}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\sig}{\sigma}

\newcommand{\R}{\mathrm R}
\newcommand{\B}{\mathrm B}
\newcommand{\D}{\mathrm D}
\newcommand{\E}{\mathrm E}
\newcommand{\F}{\mathrm F}

\title{A constructive characterization of extremal trees for domination and identifying codes}
\author{Thibault Mansuy}
\date{28 December 2026}
\begin{document}
\renewcommand{\labelitemi}{$\bullet$}
\maketitle
\begin{abstract}
For a tree $T$ of order $n\ge3$, let $\delta(T)=n-\gamma(T)-\id(T)$. Chakraborty, Foucaud, Henning and Lehtil\"a proved that $\delta(T)\ge0$ except for $P_4$ and asked which trees attain equality. We answer their Problem 2 by giving a constructive characterization of all such trees. We show that attaching any tree by an edge or identifying two roots decreases the original deficit by at most one. Both one-sided bounds are sharp. In an equality tree, every vertex of degree three admits at least one branch deletion preserving equality. At degree $d\ge4$, at least $d-1$ branches are individually deletable. We prove these sharp bounds combinatorially by exchanging code vertices at the root. Every equality tree consequently reduces to $P_3$. For the converse construction we use a computer-assisted proof. A finite algebra with 46 contextual classes yields 162 unlabelled substitutions on 26 rooted patterns. Starting from $P_3$ and $K_{1,3}$, these substitutions generate exactly the equality trees.
\end{abstract}
\section{Introduction}
For a graph $G$, the closed neighbourhood of $v$ is $N_G[v]$. A set $C\subseteq V(G)$ is an identifying code if the signatures $\sig_C(v)=N_G[v]\cap C$ are nonempty and pairwise distinct. The minimum cardinality of such a set is $\id(G)$. A dominating set only satisfies the nonemptiness condition; its minimum cardinality is $\gamma(G)$. Every tree of order at least three has an identifying code. Set
\[
 f(T)=\gamma(T)+\id(T),\qquad \del(T)=|V(T)|-f(T)
\]
for these trees. We call $T$ \emph{extremal} if $\del(T)=0$.
The starting point is the following published result.
\begin{theorem}[Chakraborty et al.\ \cite{CFHL}, Theorem 8]\label{known}
If $T$ is a tree of order at least three, $T\ne P_4$, then $\del(T)\ge0$. For $P_4$, $\gamma(P_4)=2$ and $\id(P_4)=3$, so $\del(P_4)=-1$.
\end{theorem}
Problem 2 in \cite{CFHL} asks for a characterization of the extremal trees. We solve Problem 2 by proving the constructive characterization in Theorem~\ref{construction}. Its finite operations are purely graphical, and do not require computing either invariant to apply them. The algebra proves correctness and completeness. The minimum possible number of operations is unknown.

\paragraph{Theorem A (gluing).} Attaching a nonempty tree to a tree $A$ of order at least three by one edge or by identifying one vertex gives $\delta(T)\ge\delta(A)-1$. For a second tree $B$ of order at least three both operations also satisfy $\delta(T)\ge\delta(A)+\delta(B)-1$.

\paragraph{Theorem B (pruning).} At each vertex $r$ of degree $d\ge3$ in an extremal tree $T$, some component of $T-r$ can be deleted while preserving extremality. For $d\ge4$ there are at least $d-1$ such choices. At degree three, two failed choices require a leaf and a two-vertex branch. The bounds are sharp.

\paragraph{Theorem C (contextual classes).} Under addition of a new root and identification of roots, the rooted trees fall into exactly 46 classes according to which contexts yield extremal trees. Thirteen fixed rooted completions distinguish them, and this number is optimal for such tests.

\paragraph{Theorem D (construction).} The extremal trees are precisely those generated from $P_3$ and $K_{1,3}$ by the substitutions of Theorem~\ref{construction}. Each move can be recognized by inspecting the rooted fragment alone.

Sections 3 and 4 prove A and B combinatorially. Sections 5 and 6 derive the profile transitions and use finite certificates for C and D.

The identifying code number of a tree can already be computed in linear time by Auger's algorithm \cite{Auger}. Together with linear-time domination on trees this already gives linear-time recognition. Our partial codes coincide with Auger's root-almost-identifying codes. His boundary predicates \emph{co}, \emph{adj}, \emph{fn} and \emph{id} correspond respectively to $\R$, $\B$, $\neg\D$, and $(\R\lor\B)\land\E\land\F$ below. We use monotone guaranteed profiles, normalized simultaneous domination and identification costs, and gluing at a vertex. The bound on the deficit in \emph{arbitrary} rooted contexts is what makes the contextual quotient finite.

Related papers \cite{triangle,open,partition,forced} concern maximum degree, open identifying codes, locating-dominating sets, or forced code vertices. Our search through 28 December 2026 found no previous characterization of the equality cases in Problem 2.

\section{Preliminaries and examples}\label{pre}
Let $g=\gamma$ and $i=\id$ when convenient. An identifying code remains identifying upon adding vertices to it; this observation also applies to the separation of any fixed collection of pairs.
A rooted tree is nonempty. Let $\ell$ be the one-vertex rooted tree, $L(A)$ add a new parent to the root of $A$ and designate it as root, and $M(A,B)$ identify the roots of disjoint copies of $A$ and $B$. The operation $M$ is associative and commutative up to rooted isomorphism, with identity $\ell$. Every rooted tree is a term over $\ell,L,M$; its branches $B_j$ give the product of $L(B_j)$.
Call a component of $T-r$ a branch at $r$; a branch of order two is a \emph{pendant two-vertex path}. This is distinct from identifying the root of a rooted $P_2$ with $r$, which adds just one leaf.

A partial identifying code of $X$ dominates all nonroot vertices and separates every pair of nonroot vertices. Its minimum size is $m_X$. A partial dominating set need only dominate all nonroot vertices, and its minimum size is $d_X$. Both definitions apply even to trees of order one or two. The root may be selected in either problem.

\subsection{Paths and support vertices}
For $n\ge3$, Bertrand et al.\ \cite[Theorem 3]{BCHL} give $\id(P_n)=\lfloor n/2\rfloor+1$. Also $\gamma(P_n)=\lceil n/3\rceil$ (see \cite[slide 18]{pathdom}). Indeed each selected vertex covers at most three vertices. Partition the path into consecutive triples and a possible final block of size one or two. Choose the middle of each triple and one vertex of the final block if present. This attains the lower bound. Since $\delta(P_{n+6})=\delta(P_n)+1$, checking $3\le n\le8$ and accounting for $\delta(P_4)=-1$ gives exactly $P_3,P_5,P_6,P_7,P_8,P_{10}$.
\begin{proposition}\label{supportfamily}
Suppose $T\ne P_4$ has order at least three and every vertex which is neither a leaf nor a support (a vertex adjacent to a leaf) is adjacent to a support of degree two. Then $T$ is extremal.
\end{proposition}
\begin{proof}
Let $s$ be the number of supports, $l$ the number of leaves. The disjoint support-leaf blocks force at least one dominating vertex per support, and at least as many code vertices in each block as it has leaves (at most one leaf can be uncoded, and an uncoded leaf needs its support coded). The supports dominate the entire tree by hypothesis, giving $g=s$. Each nonleaf nonsupport vertex $x$ adjacent to a degree-two support $u$ is forced into every code by the symmetric difference $N[u]\triangle N[v]=\{x\}$, where $v$ is the leaf at $u$. These forced vertices lie outside all support-leaf blocks, so $i\ge l+(n-s-l)=n-s$. Theorem~\ref{known} gives equality.
\end{proof}
This includes stars, trees all of whose vertices are leaves or supports, and trees formed by attaching at least one pendant two-vertex path to each vertex of an arbitrary tree (except $P_4$).
\begin{proposition}
Adding one leaf at a support which already has at least three leaves leaves $\del$ invariant.
\end{proposition}
\begin{proof}
Domination is unchanged, since a minimum dominating set can include the support and a new leaf used in a dominating set can be replaced by its support. Adding the new leaf to the old code distinguishes it from the support, which already sees at least two coded leaves. All other old vertices miss the new leaf. Conversely at most one leaf at a common support is uncoded. By permutation choose a minimum code of the larger tree containing the new leaf; delete it. At least two old coded leaves remain, so the support is still dominated and separated from every other vertex, while all other old signatures are unchanged. Identification increases by at least one.
\end{proof}
The equality class is not hereditary under deleting branches: the tree on vertices $0,\ldots,7$ with edges $01,02,03,04,15,56,67$ has $(g,i)=(2,5)$, while adjoining a leaf at $1$ gives $(3,6)$ and is extremal (direct finite computation).
\section{Gluing inequalities}
\begin{lemma}[Edge gluing]\label{edge}
Let $T$ be formed from disjoint nonempty trees $A,B$ by adding an edge $ab$, with $a\in A,b\in B$ and $|A|\ge3$. Then
\[
 \del(T)\ge\del(A)-1.
\]
If $|B|\ge3$, then also $\del(T)\ge\del(A)+\del(B)-1$.
\end{lemma}
\begin{proof}
Suppose first $|B|\ge3$. Take minimum identifying codes of $A$ and $B$. Their union keeps all within-side separations, by projection. For cross-side pairs, each old signature has a nonempty intersection with its own side, and only $a$ and $b$ see the other side. Thus the sole possible collision is between $a$ and $b$, and requires their original signatures to be exactly $\{a\}$ and $\{b\}$. A neighbour of $a$ in $A$ exists and is not in the code; adding it separates the pair. Therefore
\[
 i(T)\le i(A)+i(B)+1,\qquad g(T)\le g(A)+g(B).
\]
This establishes the second inequality and, by Theorem~\ref{known}, the first unless $B=P_4$. In that case orient the path so $b$ is vertex 1 or 2 and choose vertices 1,2,3 as its code. The signature of $b$ is not $\{b\}$, so no extra code vertex is needed; $\del(B)=-1$ gives the first inequality.

If $B$ is a single vertex $b$, domination increases by at most one. For a minimum code of $A$, if $a$ does not have signature $\{a\}$, add $b$. Otherwise add an uncoded neighbour of $a$ in $A$, leaving $b$ uncoded. Its signature is $\{a\}$, distinct from all old signatures. In the first case, the only old vertex seeing $b$ is $a$, which cannot collide with $b$ because its original nonempty signature was not $\{a\}$. Thus identification increases by at most one.

If $B$ is an edge $bc$, domination increases by at most one. If $a$ belongs to a minimum code of $A$, add $b,c$; otherwise add $a,b$. The new vertices are separated by the code vertex $a$; all old vertices other than $a$ are separated from them by a new code vertex. In the first case $a$ does not see $c$, in the second it retains an old code vertex other than $a$ which neither $b$ nor $c$ sees. Identification increases by at most two. The claimed bounds follow.
\end{proof}
\begin{corollary}\label{edgecor}
If $T$ is extremal and an edge deletion leaves components $A,B$ of order at least three, neither isomorphic to $P_4$, then $\del(A)+\del(B)\le1$.
\end{corollary}
Indeed apply Lemma~\ref{edge} and Theorem~\ref{known}.

The loss of one unit in the one-sided bound is attained by attaching a leaf to an end of $P_3$, producing $P_4$.
\begin{theorem}[Vertex gluing]\label{vertex}
Let $T=M(A,B)$ with $|A|\ge3$. If $|B|\ge3$, then
\begin{equation}\label{vg1}
\del(T)\ge\del(A)+\del(B)-1.
\end{equation}
For all nonempty $B$,
\begin{equation}\label{vg2}
\del(T)\ge\del(A)-1.
\end{equation}
Both constants are sharp.
\end{theorem}
\begin{proof}
Let $r$ be the shared root. For $|B|\ge3$, take minimum codes $C_A,C_B$ and unite them. Old same-side pairs retain their separation, since within a side only the root can be added to its old code and the root's new neighbours are external to all other vertices of that side. A collision of nonroot vertices from different sides can occur only when both signatures equal $\{r\}$. Then $r$ belonged to both original codes: otherwise a vertex would have had an empty original signature or a code vertex other than $r$ that persists. There is at most one such vertex per side. Add one of the colliding vertices, which was uncoded; it is not adjacent to the other. The extra code vertex is paid for by the double counting of $r$. Consequently $i(T)\le i(A)+i(B)$. Also $g(T)\le g(A)+g(B)$, and $|T|=|A|+|B|-1$, giving \eqref{vg1}.

If $B\ne P_4$ and $|B|\ge3$, \eqref{vg2} follows from Theorem~\ref{known}. For $B=P_4$ we show $i(T)\le i(A)+2$, while $g(T)\le g(A)+2$. If a minimum code of $A$ contains $r$, orient $B$ so $r$ is vertex 1 or 2 and use its code $\{1,2,3\}$: it contains $r$ and no nonroot singleton signature $\{r\}$. Otherwise, if $B=r-b-c-d$, add $b,d$. The new signatures are $\{b\},\{b,d\},\{d\}$; $r$ retains a code vertex from $A$. If $B=a-r-b-c$, add $r,b$. The new signatures of $a,b,c$ are $\{r\},\{r,b\},\{b\}$, and every old nonroot vertex sees an old code vertex other than $r$; $r$ sees such a vertex and both new code vertices. These cases prove the bound. If $B=\ell$, nothing changes; if $B=P_2$ with either root, this is a leaf addition covered by Lemma~\ref{edge}.

For sharpness let $A$ consist of a path $r-b-c$, a neighbour $s$ of $r$, and two leaves at each of $c,s$. Then $|A|=8$, $g(A)=2$, $i(A)=5$. Each support and its two leaves requires at least two code vertices: four in total would leave $r,b$ uncoded, force $c,s$ coded, and leave the coded leaf at $c$ indistinguishable from $c$. A code of size five is $r$, both leaves at $c$, $s$, and one leaf at $s$. Identify $r$ with the centre of $P_3$, adding two leaves to $r$. The result $T$ has $g(T)=3$, $i(T)=7$: six code vertices would require exactly two in each support-leaf block and leave $b$ uncoded. If $c$ is coded it collides with its coded leaf, and if not, $b$ must see $r$ only, colliding with an uncoded leaf at $r$. A code of size seven consists of $r,b,c,s$ and one leaf at each support. Thus $\del(A)=1$, $\del(B)=0$, $\del(T)=0$.
\end{proof}
\begin{corollary}[Contextual rejection]\label{reject}
An admissible rooted fragment $A$ of order at least three in an extremal tree has $-1\le\del(A)\le1$. Here an admissible fragment is a vertex $r$ together with any subset of the components of $T-r$, rooted at $r$.
\end{corollary}
The other components together with $r$ form the second factor in $M$. The result follows from \eqref{vg2} and Theorem~\ref{known}. Every subterm in a rooted expression is such a fragment of its final tree. A state of deficit at least two can therefore be rejected in any context, even when later gluing might lower its numerical deficit.
\section{Combinatorial branch pruning}\label{pruningsec}
\begin{theorem}[Pruning]\label{pruning}
Let $T$ be extremal and $r$ have degree at least three. Some branch $B$ at $r$ satisfies $\del(T-V(B))=0$.
\end{theorem}
Here and throughout the combinatorial proof, no finite-state tables are used.

\subsection{Five extension rules}
Let $A$ be rooted at $r$ with $|A|\ge3$. Attach a branch $B$ by an edge from $r$ to its root. The following rules give sufficient conditions for $f$ to increase by at most $|B|$.
\begin{enumerate}
\item[(a)] \emph{A leaf when $r$ already has a leaf.} A minimum dominating set may contain $r$ (replace an adjacent leaf if necessary). Identification increases by at most one by Lemma~\ref{edge}, and domination does not increase.
\item[(b)] \emph{A two-vertex branch $s-t$ when a minimum code contains $r$.} Add $t$ to that code; the new signatures are $\{r,t\},\{t\}$ and old signatures are unchanged. Domination increases by at most one. In addition, the existence of such a branch forces $r$ in every identifying code, since $N[s]\triangle N[t]=\{r\}$.
\item[(c)] \emph{A two-vertex branch in the presence of a leaf $u$ at $r$.} If $r$ is coded use (b). Otherwise $u$ and another neighbour $w$ of $r$ are coded (to separate $u,r$). Replace $u$ by $r$ and add $s$. Old vertices except $r,u$ retain a code vertex different from $r,u$ and remain separated. The signatures of $u,s,t$ are $\{r\},\{r,s\},\{s\}$; $r$ sees $r,s,w$. Thus the identification cost is at most one and the domination cost at most one.
\item[(d)] \emph{A four-vertex path when a minimum code contains $r$.} For an end attachment $r-b-c-d-e$ add $c,e$, giving new signatures $\{r,c\},\{c\},\{c,e\},\{e\}$. For an internal attachment of $a-b-c-d$ at $b$, add $b,c$, giving $\{b\},\{r,b,c\},\{b,c\},\{c\}$. In the latter case $r$ sees $r,b$ but not $c$; in the former case it sees no new code vertex. In either case all new vertices have a branch code vertex, distinct from old nonroot signatures. Domination increases by at most two.
\item[(e)] \emph{An end-attached four-vertex path when a minimum dominating set contains $r$.} Add only $d$ for domination in $r-b-c-d-e$. For identification choose a code of size three on $B$ with signature of $b$ not $\{b\}$ and use the union. Moreover, if $A$ already has an end-attached four-vertex path, a minimum dominating set may contain $r$: without $r$ the cost is at least the sum of the domination numbers of the branches, while including $r$ and using one fewer dominating vertex on this path attains that bound or better.
\end{enumerate}
\begin{figure}[ht]
\centering
\setlength{\unitlength}{0.85mm}
\begin{picture}(142,31)
\put(4,27){\small (a)}
\put(10,12){\circle*{2}}\put(9,8){\scriptsize $r$}
\put(10,12){\line(-1,1){7}}\put(3,19){\circle*{1.8}}
\put(10,12){\line(1,1){7}}\put(17,19){\circle{2}}
\put(28,27){\small (b)}
\put(34,12){\circle*{2}}\put(33,8){\scriptsize $r$}
\put(34,12){\line(1,1){7}}\put(41,19){\circle{2}}\put(41,19){\line(1,0){7}}\put(48,19){\circle*{1.8}}
\put(55,27){\small (c)}
\put(62,12){\circle*{2}}\put(61,8){\scriptsize $r$}
\put(62,12){\line(-1,1){7}}\put(55,19){\circle{2}}\put(62,12){\line(1,1){7}}\put(69,19){\circle*{1.8}}\put(69,19){\line(1,0){7}}\put(76,19){\circle{2}}
\put(83,27){\small (d)}
\put(86,12){\circle*{2}}\put(85,8){\scriptsize $r$}
\put(86,12){\line(1,1){7}}\put(93,19){\circle{2}}\put(93,19){\line(1,0){7}}\put(100,19){\circle*{1.8}}\put(100,19){\line(1,0){7}}\put(107,19){\circle{2}}\put(107,19){\line(1,0){7}}\put(114,19){\circle*{1.8}}
\put(86,12){\line(1,-1){5}}\put(91,7){\circle*{1.8}}\put(91,7){\line(1,1){5}}\put(96,12){\circle{2}}\put(91,7){\line(1,0){7}}\put(98,7){\circle*{1.8}}\put(98,7){\line(1,0){7}}\put(105,7){\circle{2}}
\put(119,27){\small (e)}
\put(118,12){\circle*{2}}\put(117,8){\scriptsize $r$}
\put(118,12){\line(1,1){5}}\put(123,17){\circle{2}}\put(123,17){\line(1,0){5}}\put(128,17){\circle{2}}\put(128,17){\line(1,0){5}}\put(133,17){\circle*{1.8}}\put(133,17){\line(1,0){5}}\put(138,17){\circle{2}}
\end{picture}
\caption{Local branch shapes for rules (a)--(e). Filled vertices illustrate the indicated choices (code choices in (b)--(d), dominating vertices in (e)); unspecified parts of $A$ are omitted. The two paths in (d) are alternative attachments. In (c) the other coded neighbour $w$ is not drawn. In (a) no code choice is prescribed.}
\end{figure}
\subsection{Reduction to branch types}
\begin{proof}[Proof of Theorem~\ref{pruning}]
Write $B_1,\ldots,B_d$ for the branches, $b_j$ for their roots, and $A_j=T-V(B_j)$. All $A_j$ have at least three vertices. If some $A_j=P_4$, then $d=3$ and there is a leaf and a two-vertex branch at $r$. Remove the latter; by (c) the remaining tree has deficit at most zero. If it is not $P_4$, Theorem~\ref{known} finishes. Otherwise the three branches have orders $1,2,2$ and removing the leaf gives the extremal $P_5$.

Suppose no $A_j=P_4$ and none is extremal. By Theorem~\ref{known} and Lemma~\ref{edge}, each $\del(A_j)=1$, so
\begin{equation}\label{eqprune}
 f(T)-f(A_j)=|B_j|+1. 
\end{equation}
By Corollary~\ref{edgecor}, any branch of order at least three other than $P_4$ is extremal. Call these branches ordinary. The five exclusions below follow immediately from the extension rules and \eqref{eqprune}.
\begin{center}
\begin{tabular}{ll}
\toprule
Forbidden coexistence&Rule contradicting \eqref{eqprune}\\
\midrule
Two leaves&(a), delete either\\
Two two-vertex paths&(b), delete either\\
Leaf and two-vertex path&(c), delete the path\\
Two-vertex path and $P_4$&(d), delete $P_4$\\
Two end-attached $P_4$&(e), delete either\\
\bottomrule
\end{tabular}
\end{center}

\emph{At least one ordinary branch.}
For each ordinary $B_j$, equality in the edge-gluing bounds is forced by \eqref{eqprune}:
\begin{equation}\label{eqordinary}
 g(T)=g(A_j)+g(B_j),\qquad i(T)=i(A_j)+i(B_j)+1.
\end{equation}
The proof of Lemma~\ref{edge} implies that \emph{every} minimum code of $A_j$ and of $B_j$ gives its root a singleton signature (respectively $\{r\}$ and $\{b_j\}$); otherwise their union would already identify $T$.

A leaf at $r$ is impossible, since in $A_j$ it is either coded or has signature $\{r\}$, both contrary to the singleton requirement. An internally attached $P_4$ with attachment vertex $b$ is impossible: in the path $a-b-c-d$, $N[c]\triangle N[d]=\{b\}$, forcing $b$ in the code of $A_j$. The exclusions leave $k\ge2$ ordinary branches and at most one special branch, either a two-vertex path or an end-attached $P_4$.

For each branch $B_h$, let $\lambda_h$ be the least number of code vertices in it when a coded parent $r$ is supplied, $b_h$ is uncoded, all vertices of $B_h$ are identified, and none has signature $\{r\}$. These minima are finite: each branch occurs in some $A_j$ with ordinary $j\ne h$, whose minimum code is singleton at $r$. Combining such choices around a coded $r$ gives an identifying code with signature $\{r\}$ there, because all other signatures contain a code vertex in their own branch. Therefore, for ordinary $j$,
\begin{equation}\label{eqcost}
 i(A_j)=1+\sum_{h\ne j}\lambda_h,\qquad
 \lambda_j\ge i(B_j)+1.
\end{equation}
The second inequality follows by extending a singleton code of $A_j$ to $T$ and applying \eqref{eqordinary}. The special branch, if present, has $\lambda=1$ for the two-vertex path (code its far end), or $\lambda=2$ for the end-attached four-vertex path (code $c,e$). The latter lower bound follows because $c,d,e$ require three distinct nonempty signatures while none sees $r$.

Fix an ordinary $j$. If at least two ordinary branches remain in $A_j$, code $r$, take minimum full codes of the remaining ordinary branches and a $\lambda$-choice on the special branch if present. All nonroot vertices see a code vertex in their branch. The root sees two different branch roots, so cannot collide with any other vertex. The cost is strictly below \eqref{eqcost}, a contradiction. Otherwise exactly one ordinary branch and one special branch remain. Code $r$, choose a minimum full code of the ordinary branch, and code both vertices of the two-vertex path or $b,c,d$ on the four-vertex path. The special code costs $\lambda+1$. Again all branch signatures are nonempty and pairwise distinct within each branch, the root sees both coded branch roots, and no collision is possible. By \eqref{eqcost} this code costs at most $i(A_j)$ yet is not singleton at $r$, a contradiction.

\emph{No ordinary branch.}
The exclusions imply there is no two-vertex branch and at most one leaf, so there are at least two branches $P_4$. Delete one, say $B_j$. In $A_j$ there remain $m\ge1$ four-vertex paths and possibly a leaf ($\varepsilon=0$ or $1$). Without $r$ in the code, each path requires three code vertices and the leaf is forced: the cost is at least $3m+\varepsilon$. Code $r$ and take the two code vertices in each path prescribed in (d). With no leaf this identifies $A_j$: the root sees no new code vertex if all attachments are at ends, and otherwise every coded internal attachment vertex sees a branch code vertex not seen by $r$. If there is a leaf, leave it uncoded. The same choice works if at least one path is attached internally; otherwise use $\{b,c,d\}$ instead of $\{c,e\}$ on one end-attached path. Then the root sees $b$ and is separated from the leaf, and $b$ sees $c$ in addition. This costs at most $1+2m+\varepsilon\le3m+\varepsilon$. Thus a minimum code containing $r$ exists. Rule (d) now contradicts \eqref{eqprune}.

All possibilities have been ruled out.
\end{proof}
\subsection{Root exchange}
\begin{lemma}[Root exchange]\label{local}
Let $B$ be an extremal tree rooted at $b$, with $d_B=g(B)$. Suppose every minimum identifying code gives $b$ signature $\{b\}$. Then a partial identifying code of size at most $i(B)$ contains $b$ and a neighbour of $b$.
\end{lemma}
\begin{proof}
Suppose no such partial code exists. Fix a minimum full code $C$ of $B$. For each component $X$ of $B-b$ rooted at its neighbour $x$ of $b$, set $C_X=C\cap V(X)$ and $\lambda_X=|C_X|$. Then $x$ is uncoded, and $C_X$ is a partial code of $X$. Every vertex of $X$ sees a code vertex in $X$, since otherwise its signature in $B$ would be empty or equal to that of $b$. In particular $X$ cannot be a singleton.

\emph{Step 1.} We have $m_X=\lambda_X$ and every minimum partial code of $X$ excludes $x$. Indeed, if a partial code of $X$ containing $x$ costs at most $\lambda_X$, replace $C_X$ by it. The coded parent $b$ separates $x$ from every other vertex in $X$. All vertices of $X$ see an internal code vertex, so no collision across branches can occur. We have obtained the forbidden partial code of $B$ (a collision with $b$ itself is allowed). Any partial code cheaper than $\lambda_X$ could be augmented by $x$ to achieve the same contradiction. This proves both assertions.

\emph{Step 2.} For each branch,
\[
 e_X=|X|-g(X)-\lambda_X\ge0.
\]
For order two a minimum partial code can contain the root, contrary to Step 1. On $P_4$ a partial code needs at least two vertices to give the three nonroots distinct nonempty signatures. With root at an end, number the path from that end and take $\{2,4\}$. With root at vertex 2, take $\{2,3\}$, which also rules out this rooting by Step 1. Thus $e_X=0$ on the remaining $P_4$. In all other cases apply Theorem~\ref{known} and $\lambda_X=m_X\le i(X)$. Since $i(B)=1+\sum_X\lambda_X$ and $B$ is extremal,
\[
 g(B)=\sum_X g(X)+\sum_X e_X.
\]
On the other hand $g(B)=d_B\le\sum_X g(X)$ by taking full dominating sets of the branches. Hence every $e_X=0$ and $g(B)=\sum_X g(X)$. For every $X\ne P_4$ we conclude $i(X)=m_X=\lambda_X$ and $X$ is extremal. In particular every minimum full code of such an $X$ excludes $x$.

\emph{Step 3.} Each $X$ satisfies $d_X\le g(X)-1$. For the end-rooted $P_4$, vertex 3 alone dominates all nonroots. Otherwise choose a minimum full code of $X$, which excludes $x$. For each component $Y$ of $X-x$, the restriction is a full code of $Y$, as the missing vertex $x$ supplies no code vertex. Thus $Y$ cannot have order two. If some $Y$ is a singleton, remove its sole code vertex and code $x$ instead. This is a partial code of $X$ since that singleton sees $x$ and all other branches retain their internal code vertices and separations. If some $Y=P_4$, replace its at least three code vertices by the two prescribed in rule (d) and code $x$. Again all nonroots are identified, with each signature containing a code vertex of its own branch. Both replacements contradict Step 1 because $i(X)=m_X$. Consequently each $Y$ has order at least three and differs from $P_4$. We claim $i(X)=\sum_Y i(Y)$. The restriction gives one inequality. Conversely the union of minimum codes of the $Y$ is a partial code of $X$, giving $m_X\le\sum_Y i(Y)$. Since $m_X=i(X)$, equality follows, and therefore
\[
 d_X\le\sum_Y g(Y)\le\sum_Y(|Y|-i(Y))=|X|-1-i(X)=g(X)-1.
\]

\emph{Step 4.} Coding the root for domination gives
\[
 \sum_X g(X)=g(B)\le 1+\sum_X d_X
 \le 1+\sum_X g(X)-\deg_B(b).
\]
Thus $b$ has exactly one neighbour $x$. If $X$ is the end-rooted $P_4$, then $B=P_5$ and its three internal vertices form a minimum code excluding $b$, a contradiction. Otherwise add $x$ to a minimum full code of $X$ excluding $x$. Leave $b$ uncoded. Every vertex of $X$ retains an old code vertex distinct from $x$, so $b$ alone sees just $x$. The resulting full code has size $1+i(X)=i(B)$, again contradicting the singleton hypothesis.
\end{proof}

\subsection{Sharp bounds on the number of deletable branches}
\begin{theorem}[Quantitative pruning]\label{stronger}
If $T$ is extremal and $\deg_T(r)=d\ge4$, at least $d-1$ branches are individually deletable while preserving extremality. If $d=3$, at least one branch is deletable; if two are not, $r$ has both an adjacent leaf and a pendant two-vertex path. Both degree bounds are sharp.
\end{theorem}
\begin{proof}[Combinatorial proof of Theorem~\ref{stronger}]
Call a branch bad if deleting it fails to preserve extremality. If any deletion leaves $P_4$, then $d=3$ and there are a leaf and a two-vertex branch. Theorem~\ref{pruning} suffices in this case. Otherwise suppose two branches are bad. For either such branch $B$, the remainder $A_B$ has deficit one, so $f(T)-f(A_B)=|B|+1$. By Lemma~\ref{edge}, a bad branch is a leaf, a two-vertex path, an end-attached or internally attached $P_4$, or an ordinary extremal branch. All other branches are arbitrary subject to extremality of the whole tree. In particular we do not assume that those branches are extremal and allow deficit one.

The five exclusions in the proof of Theorem~\ref{pruning} apply to a pair of bad branches because each argument only uses the deficit of the remainder of one of those two branches. A leaf also rules out a bad end-attached $P_4$ by (e). For an internally attached $P_4$ in the presence of a leaf $u$, delete the path and take a minimum code of the remainder. If $r$ is coded, use (d). Otherwise $u$ and another neighbour $w$ of $r$ are coded. Exchange $u$ for $r$ and add $b,c$ on the path $a-b-c-d$ attached at $b$. The signatures of $u,a,b,c,d$ become $\{r\},\{b\},\{r,b,c\},\{b,c\},\{c\}$. The root sees $r,b,w$, and all other old vertices retain their old code vertices and separations. The cost increases by at most two for each invariant, excluding this pair.

If one of two four-vertex paths is internally attached, keep it and delete the other. The remainder admits a minimum code containing $r$. Indeed, if $r$ is uncoded the internal path requires at least three code vertices including $b$, forced by $c,d$. Replace its code by $b,c$ and add $r$. The signatures are those of (d), and $r$ sees $b$ but not $c$. Old nonroots outside the path cannot see $b$ and retain their old separations. Rule (d) now excludes the deleted path being bad.

Suppose an ordinary branch $B$ is bad. As in \eqref{eqordinary}, every minimum code of $A_B$ and of $B$ is singleton at its root, and $i(T)=i(A_B)+i(B)+1$. This excludes a leaf or an internally attached $P_4$ at $r$. A two-vertex branch $s-t$ would have $t$ coded and $s$ uncoded in a minimum code of $A_B$. Indeed $s$ is absent because $r$ is singleton, and without $t$ the signature of $s$ would equal that of $r$. Exchange $t$ for $s$ and append a full minimum code of $B$. The root sees two coded branch roots, the new signatures on the two-vertex path are $\{r,s\},\{s\}$, and all other branch vertices see an internal code vertex. This saves the extra unit, a contradiction.

If two ordinary branches $B,C$ are bad, define the costs $\lambda$ as in \eqref{eqcost} for all branches. Each occurs in at least one of $A_B,A_C$, so the costs are finite. Equation~\eqref{eqcost} applies to both bad branches. Code $r$, take full minimum codes on $B,C$ and $\lambda$-solutions elsewhere. The root sees two coded branch roots. The cost is at most $i(A_B)+i(B)-1$, a contradiction.

Only an ordinary bad branch $B$ and a bad end-attached four-vertex path $P$ remain. Every minimum dominating set of $A_P$ excludes $r$ by (e), hence costs at least the sum of the domination numbers of its branches. If $d_B<g(B)$, choosing $r$, a partial dominating set of $B$ and full minima elsewhere would attain at most that lower bound, a contradiction. Thus $d_B=g(B)$. Apply Lemma~\ref{local} to $B$ and append its partial code to a minimum code of $A_B$. The coded parent $r$ separates $b$ from the other vertices of $B$. Every nonroot in the old tree retains a code vertex outside $r$, and every vertex of $B$ sees a code vertex in $B$. The root $r$ sees exactly $r,b$, while $b$ also sees a coded child. The union is identifying at cost at most $i(A_B)+i(B)$, the final contradiction.

For sharpness at degree three use two leaves and a two-vertex path. Each leaf deletion leaves $P_4$ and the path deletion leaves $P_3$. The tree itself has domination number two and identifying number three (the root is forced, a leaf and a path vertex are needed, and these three suffice with the near path vertex).

For $d\ge4$ take $k=d-2$ two-vertex paths, a leaf and a branch $u-v$ with two leaves at $v$, attached by $ru$. The order is $2k+6$ and the domination number is $k+2$ by disjoint support blocks. Every code contains $r$, a vertex on each two-vertex path and two vertices in the block of $v$. Equality in this lower bound would leave $u$ and the leaf at $r$ uncoded. If $v$ is coded it collides with its coded leaf, and otherwise $u$ collides with the leaf at $r$. Thus at least $k+4$ code vertices are needed, and Theorem~\ref{known} gives equality. After removing the leaf at $r$, a dominating set of size $k+1$ consists of $v$ and the near vertices of the paths. An identifying code of size $k+3$ consists of $r$, the two leaves at $v$ and the near vertices of all paths. Indeed $r$ sees at least two such vertices, $u$ sees only $r$, and each path has signatures $\{r,s\},\{s\}$ for its near vertex $s$. Thus the remaining tree of order $2k+5$ has positive deficit.
\end{proof}
\begin{corollary}[Connectivity under pruning]\label{connect}
Every extremal tree can be reduced to $P_3$ by branch deletions through extremal trees.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{pruning} until the tree is a path. A path of order at least three can be truncated to $P_3$ by deleting its terminal branch if its order is larger than three.
\end{proof}
This is not itself an unconditional construction: its inverse deletions require choosing branches whose insertion preserves equality. In particular, deleting either leaf of $P_5$ gives $P_4$, which is not extremal.
\section{Exact rooted profiles and a finite recognition algebra}\label{profiles}
For a rooted tree $A$ with root $r$, a partial identifying code dominates each nonroot vertex and separates every pair of nonroot vertices at distance at most two. Pairs at greater distance have disjoint nonempty signatures. Define the following five guarantees.
\[
\begin{array}{cl}
\R&r\text{ belongs to the code};\\
\B&\text{some child of }r\text{ belongs to the code};\\
\D&\text{each child sees a code vertex other than }r;\\
\E&r\text{ is separated from each child};\\
\F&r\text{ is separated from each grandchild}.
\end{array}
\]
A partial code is full if and only if $(\R\lor\B)\land\E\land\F$. A partial dominating set dominates all nonroot vertices, with guarantees $\R,\B$. All guarantees are monotone under addition of code or dominating vertices.
For a subset $S$ of the guarantees let $m_A(S)$ and $d_A(S)$ be the minimum cost of a partial code and partial dominating set satisfying $S$, respectively (unrequired guarantees are free; impossible costs are $\infty$). Write $m_A=m_A(\emptyset)$, $d_A=d_A(\emptyset)$, and
\[
 I_A(S)=m_A(S)-m_A,\qquad H_A(S)=d_A(S)-d_A .
\]
\begin{lemma}[Normalization]\label{norm}
All finite entries of $I_A$ are in $\{0,1,2,3\}$ and of $H_A$ in $\{0,1,2\}$.
\end{lemma}
\begin{proof}
For partial domination, adding the root and a child, if any, ensures every feasible guarantee. For identification, at most one child can lack a code vertex outside the root, since two such children would have equal signatures in a partial code. If there are at least two children, add $r$ and two children, including the possibly deficient child. All guarantees hold: each child sees an own-side code vertex, distinct children stay separated, each grandchild is separated from $r$ by $r$, and each child is separated from $r$ by a different coded child. If there is a single child, add $r$, that child and a grandchild if one exists. In the two-vertex tree $\E$ is impossible, and all feasible guarantees hold. If there is no child, only $\B$ is impossible and the universal conditions are vacuous.
\end{proof}
Define the additional closure costs
\[
 G_A=\min(H_A(\R),H_A(\B)),\quad
 J_A=\min(I_A(\R\E\F), I_A(\B\E\F)).
\]
For order at least three, $\gamma(A)=d_A+G_A$, $\id(A)=m_A+J_A$ and
\begin{equation}\label{defq}
 q_A=|A|-d_A-m_A,\qquad \del(A)=q_A-G_A-J_A.
\end{equation}
In particular $G_A\le1$, $J_A\le3$. We give the precise finite transitions next, including the argument that they compute graph invariants rather than heuristic approximations.
\subsection{The unary operation}
Use $p=(R,B,D,E,F)$ to denote the Boolean indicators in a given guarantee set in $A$, and let $x$ indicate whether the new root of $L(A)$ is coded. The condition for validity and the resulting guarantees are
\begin{align*}
 &x\lor((R\lor B)\land E\land F),\\
 &(R',B',D',E',F')=(x,R,R\lor B,B,x\lor D).
\end{align*}
Indeed the old root must now be dominated and separated from its old children and grandchildren; coding the parent resolves these requirements if needed. The new child is the old root, so its nonparent domination is $R\lor B$. The new root and its child differ on the old children, giving $E'=B$. Their distance-two pairs (old children of the old root) differ if $x$ or a nonparent code vertex in the child's signature is present, giving $F'=x\lor D$. For domination the validity test is $x\lor R\lor B$ and the new guarantees are $(x,R)$.
For each required set $S$, minimize $x+I_A(p)$ (or $x+H_A(p)$ for domination) subject to the condition and resulting guarantees containing $S$. Denote these minima by $K_I(S),K_H(S)$. Feasible choices give actual partial sets with the asserted guarantees, and conversely every partial set restricts to a partial set in $A$ whose actual guarantees satisfy the condition and reproduce its exact new profile. Hence
\[
 m_{L(A)}(S)=m_A+K_I(S),\qquad d_{L(A)}(S)=d_A+K_H(S).
\]
\subsection{The binary operation}
For guarantee sets $p,p'$ in $A,B$, the compatibility condition for codes is $D\lor D'$. The only new nonroot pairs at distance at most two consist of a child on each side. They collide exactly when each side has a child seeing only $r$; the compatibility condition prevents this. The output guarantees are
\begin{align*}
 R''&=R\lor R', &B''&=B\lor B', &D''&=D\land D',\\
 E''&=(E\lor B')\land(E'\lor B),\\
 F''&=(F\lor R'\lor B')\land(F'\lor R\lor B).
\end{align*}
A coded child on the other side separates the common root from every child on the first side. For a grandchild, either such a coded child or a newly supplied root code vertex distinguishes it from the root. All nonroot within-side separations are preserved. Domination has no compatibility restriction and has the guarantees $R\lor R',B\lor B'$.
Minimize the residual cost
\[
 I_A(p)+I_B(p')-\mathbf1_{R\land R'}
\]
subject to compatibility and the required output guarantees, and similarly for $H$.
To prove equality, first choose partial sets realizing the chosen guarantees. Their actual guarantees may be stronger, and their union can have an even smaller cost if $r$ was included on both sides without being required. The monotone formulas therefore give a real partial set at cost no greater than the proposed value. Conversely any partial set on the union restricts to valid partial sets on the two sides. Take their \emph{actual} guarantees; their root inclusion bits agree, the formulas give the actual output guarantees, and the cost is exactly the sum minus the double count. The minima for those guarantees can only be smaller. Both inequalities prove that
\[
 m_{M(A,B)}(S)=m_A+m_B+K_I(S),\quad
 d_{M(A,B)}(S)=d_A+d_B+K_H(S).
\]
\subsection{States and rejection}
Track $h_A=\min(3,|A|)$ and the state $(h_A,H_A,I_A,q_A)$. After either operation normalize the residual tables by subtracting their empty-set minima. Put $u=K_I(\emptyset)+K_H(\emptyset)$. Then
\[
\begin{array}{ll}
 q_{L(A)}=q_A+1-u,& h_{L(A)}=\min(3,h_A+1),\\
 q_{M(A,B)}=q_A+q_B-1-u,&h_{M(A,B)}=\min(3,h_A+h_B-1).
\end{array}
\]
When $h=3$ and $q-G-J\ge2$, enter an absorbing rejecting state $\bot$. This is sound in all contexts by Corollary~\ref{reject}. For all other states of order at least three, $-1\le\del\le1$, so $-1\le q\le5$. For order one and two, respectively, $q=1,0$. Together with Lemma~\ref{norm} this is a finite universe. The state $\ell$ has $h=1,q=1$, the root bit freely chosen with its cost, $\B$ impossible, and the three universal guarantees vacuous. Accept exactly the nonabsorbing states with $h=3$ and $q=G+J$.
\begin{theorem}\label{rec}
This finite deterministic algebra recognizes precisely the extremal trees, rooted arbitrarily.
\end{theorem}
\begin{proof}
The base and transitions evaluate the partial minima exactly prior to rejection. Contextual rejection ensures no accepted tree is lost. For unrejected trees \eqref{defq} gives the acceptance condition.
\end{proof}
\section{The quotient and the constructive characterization}\label{quotient}
The following numerical assertions are exact finite computations, not extrapolations from small trees. Starting with $\ell$ and $\bot$, close under $L$ and all unordered pairs under $M$, recording witnesses for newly reached states. Verify that $\bot$ is reachable too. The certificate records $250$ states including the absorber:
\begin{center}
\begin{tabular}{lr}\toprule
State type&Count\\\midrule
Order at least three, deficit $-1$&2\\
Order at least three, deficit $0$&81\\
Order at least three, deficit $1$&164\\
Orders one and two&2\\
Absorber&1\\\bottomrule
\end{tabular}
\end{center}
The tables use only integer costs (99 encodes $\infty$, safely larger than all finite residuals); the verifier independently implements the profile formulas and checks every entry, all witnesses and the quotient.
Define two rooted trees to be contextually equivalent if every one-hole term over $\ell,L,M$ accepts both or rejects both. This is a congruence. Start with the accept/reject partition and refine a state by its current class, the class of its unary image and the class of each product with every reachable state. A stable partition is a congruence preserving acceptance; each split is witnessed by a distinguishing context, inductively. Thus it is exactly the contextual equivalence.
\begin{theorem}[Finite certificate]\label{quot}
The contextual quotient has 46 classes: 31 accepting, 14 nonaccepting but extendible to acceptance, and one dead class. Among deterministic algebras respecting $\ell,L,M$ and recognizing the language, 46 is minimal.
\end{theorem}
\begin{proof}
The first refinement of the 250 states gives 46 classes and the next is stable. The supplied checker verifies all $31\,375$ unordered binary and 250 unary transitions, reachability, stability and distinction. The previous paragraph proves minimality. The count 250 is representation-dependent; 46 is intrinsic to the chosen language and operations.
\end{proof}
Let $Q$ denote this quotient, $F:Q\to\{0,1\}$ acceptance, and continue writing $M,L$ for its operations. Labels of the classes are arbitrary, fixed by the supplement. A class is live if some context accepts it; the unique dead class is absorbing for both operations.
\begin{theorem}[Thirteen completion tests, finite certificate]\label{probes}
There exist 13 rooted trees $B$ of order at most six such that the answers to whether $M(A,B)$ is extremal determine the contextual class of $A$. No family of fewer fixed rooted trees used in this way suffices.
\end{theorem}
\begin{proof}
Encode a rooted tree by balanced parentheses containing the sorted encodings of its children; the leaf is \code{()}. The 13 completion trees are listed below. Exhaustive checks of the $46\times46$ completion matrix give 46 distinct rows restricted to these columns. Of all 46 columns, 12 are forced, since for each there exists a pair of rows differing in that column alone. These 12 do not distinguish classes 4 and 7, so one further column is necessary. Since every rooted completion has one of the 46 classes, the lower bound is unrestricted.
\end{proof}
\begin{center}\begin{tabular}{rll@{\qquad}rll}\toprule Class&Encoding&Order&Class&Encoding&Order\\\midrule
0&\code{()}&1&9&\code{(()()())}&4\\
2&\code{(())}&2&10&\code{((((()))))}&5\\
3&\code{((()))}&3&11&\code{((((())())))}&6\\
4&\code{(()())}&3&12&\code{(((()())))}&5\\
5&\code{(((())))}&4&14&\code{(((((())))))}&6\\
6&\code{((())())}&4&15&\code{((((())))())}&6\\
7&\code{(((())()))}&5&&&\\
\bottomrule\end{tabular}\end{center}
The quotient additionally satisfies $x^3=x^4$ for every $x$ under the commutative monoid operation $M$, as verified by its full table. Hence multiplicities of each of the 33 types in the image of $L$ may be truncated at three. The bound is sharp because types 2 and 29 have $x^2\ne x^3$. It follows, in particular, that the equality class is definable in monadic second-order logic on trees: existentially choose a root and a partition of vertices into the 46 states, require each local transition with child counts truncated at three, and require an accepting state at the root. The language itself is infinite, since every star of order at least three belongs to it. Its finite contextual quotient and the threshold on multiplicities allow this logical description without comparing two unbounded cardinalities.
\subsection{A constructive characterization}\label{constructsec}
A graphical substitution at vertex $v$ replaces an admissible fragment (as in Corollary~\ref{reject}) by a rooted tree, retaining $v$ and every component outside the fragment unchanged. The tree may be rooted at an arbitrary vertex for each operation. No auxiliary vertex labels are used.
For each live class choose a rooted representative $R_i$ minimizing order, then lexicographic parenthesis encoding among trees of that order. The representatives are computed by relaxation on the finite algebra. Each improvement reduces the pair (order, encoding); once a class is reached there are finitely many encodings of any bounded order. At stability, induction on terms establishes minimality: $M$ and $L$ preserve the order comparison for fixed context, and for equal order the lexicographic comparison is preserved. To see the latter, balanced encodings have no proper prefixes, and the sorted child lists for two trees of equal order cannot stand in a proper-prefix relation. Adding the same child multiset preserves their first difference. All chosen representatives have at most 11 vertices.
Let $\att(A,B)=M(A,L(B))$. For each pair of live representatives $R_i,R_j$ whose attachment is live of class $k$, include the rule $\att(R_i,R_j)\to R_k$ if nontrivial. There are 378 distinct nontrivial rules. They reduce the pair (order, encoding). A rooted tree in a live class unlike its representative contains a reducible fragment: inductively either a child contains one, or all children are representatives and the first prefix of the children which fails to be a representative yields a rule. Each prefix is live, since the dead class is absorbing.
Sort the 378 larger patterns by order then encoding, discarding one if it already contains a retained larger pattern as an oriented rooted fragment. The remaining set has 162 rules; 156 reduce order, and six reduce only lexicographic encoding. Every original larger pattern contains one of the retained patterns. Hence a live tree different from its representative always contains a retained reducible fragment. Reduction terminates with fixed root, because the measure strictly decreases for the whole rooted tree. All representatives are verified irreducible. The accompanying CSV also stores the rules in the constructive direction as \code{construct\_from}, \code{construct\_to}. They have at most 19 vertices.
There are 31 accepting rooted representatives and 20 distinct unrooted trees after forgetting those roots. For each of these 20 trees a finite path of reductions with arbitrary root choices leads to $P_3$ or $K_{1,3}$. The supplement supplies and checks every path. The canonical unrooted encodings, defined by taking the smallest encoding over all roots, are \code{((()))} and \code{((()()))}, respectively; the latter star is rooted at a leaf, not at its centre.
\begin{theorem}[Constructive characterization, finite certificate]\label{construction}
The extremal trees of order at least three are exactly the trees obtainable from $P_3$ or $K_{1,3}$ by the 162 graphical substitutions in Appendix~\ref{moves}, applied at arbitrary vertices. The rules can be organized into 26 gadgets: each starts from one fixed representative and permits any of its listed alternative rooted forms.
\end{theorem}
\begin{proof}
Both bases are extremal. Each substitution preserves the fragment's class in $Q$ and therefore, by congruence, preserves the extremality of the whole unrooted tree when rooted at the substitution vertex. Conversely, root an arbitrary extremal tree and apply inverse substitutions to reach an accepting representative. Forget the root and use its certified path to a base. Reverse this sequence to construct the original tree. All operations are determined by rooted isomorphisms of actual graph fragments, not the value of an invariant of the ambient tree.
\end{proof}
Appendix~\ref{moves} specifies the full construction. For example, rule R001 replaces three leaves at a common vertex by a pendant path of length three and a leaf at that vertex. Any other branches at the vertex are retained. The claim concerns exactly the generated family. Minimality of this list of operations is not required.
\subsection{Branch multiplicities and stabilizers}
The following results follow from finite checks on $Q$. Let $\mathcal B=\operatorname{im}(L)\setminus\{\text{dead}\}$; it contains 32 branch types. A product of branch types is live only if every subproduct is live.
\begin{theorem}[Three-factor cores, finite certificate]\label{core}
Every live product of branch types has a submultiset of at most three factors with the same product. The inclusion-minimal such multisets, called cores, number 265 over the live classes, with counts $1,32,150,82$ for orders zero through three.
\end{theorem}
\begin{proof}
Check all $\binom{35}{4}=52\,360$ four-factor multisets of branch types. Whenever the product is live, at least one factor can be deleted without changing it. In any larger live product, choose four factors and apply that check to the live subproduct; deleting that factor preserves the entire product. Iterate. Count the inclusion-minimal products of size at most three by enumeration. Cores of size three exist, so the bound is sharp.
\end{proof}
For a live class $c$ put $S(c)=\{b\in\mathcal B:M(c,b)=c\}$. All products of class $c$ are exactly a core of class $c$ together with any multiset of factors from $S(c)$: deleting a redundant factor preserves $c$, so every removed factor stabilizes $c$; the converse is immediate. The 13 classes with nonempty $S(c)$ form seven families of stabilizers:
\begin{center}
\begin{tabular}{ll}
\toprule
Classes $c$&Branch types in $S(c)$\\\midrule
7,18&3,5,7,8,11,13,14,20\\
8,13,31,32&8\\
9&2,3,5,7,8,11,12,13,14,20,29,36,43\\
11,37&5,11\\
20,33&5,8,11,13,14,20\\
23&5,11,12\\
24&3,5,7,8,11,12,13,14,20,29,36,43\\\bottomrule
\end{tabular}
\end{center}
For example, the star $K_{1,3}$ rooted at its centre has class 9; the 13 types in that row can be attached in arbitrary combination, including repeated pendant two-vertex paths. The actual graphical forms are given in the supplementary data.

\paragraph{Independent finite check of pruning within the quotient.}
The supplementary program tests all 25,600 ordered triples consisting of a product of at least two branch types and two further branch types. Whenever the total product accepts, deleting at least one of the two designated factors preserves acceptance. Among 311 accepting multisets of three branch types, exactly six allow two failed deletions. Each contains the leaf and two-vertex types. This calculation confirms Theorem~\ref{stronger} within the same algebra.
\clearpage\section{Verification and reproducibility}
The \texttt{anc/} directory in the Hexagon source archive gives the complete transition tables, substitutions, base reduction paths and independent verification programs. The transition checker recomputes the formulas of Section~\ref{profiles}. Their graph interpretation relies on the proofs in that section. The rule checker tests all 585 live representative attachments and checks paths from the 20 unrooted representatives to the two bases.

A separate subset enumeration through order 15 found 5,551 extremal trees of orders 4 to 15. All 17,446 vertices of degree at least three satisfy Theorem~\ref{stronger}. Testing the 162 substitutions in 37 rooted contexts by integer programming gave no disagreement in 5,994 comparisons. The supplement specifies the test ranges, software and outcomes.

A further audit used each of the 46 representatives as a completion for each rule. For both resulting trees, a separate solver minimized hitting sets for the closed neighbourhoods and, for identification, their nonempty pairwise symmetric differences. Pairs with disjoint closed neighbourhoods need no additional constraint. To solve a nonempty family, select a smallest constraint and minimize over its vertices, deleting all constraints hit by the chosen vertex and adding one to the recursive cost. An empty family costs zero. Distinct vertices of trees of order at least three have distinct closed neighbourhoods. All 7,452 comparisons agreed with the quotient, including 1,179 accepting cases, with orders up to 29. This tests each class on one representative. Universality follows from the congruence proof.

\paragraph{Formal verification and scope.}
The same sources were checked with Lean 4.37.1 and 4.19.0. The supplement checks all 250 unary and 31,375 unordered binary transitions, acceptance, quotient compatibility, and preservation and orientation of the 162 rules. The 13 columns separate the 46 classes by direct kernel computation. The larger table and path checks use \texttt{native\_decide} and therefore trust native evaluation.

For an undirected graph with a distinguished root, \texttt{Boundary.closure} equates feasibility at any integer budget with feasibility of one of two closing profiles, for both domination and identification. The root is a separate coordinate. The vertex list enumerates the remaining vertices once each. The formal $F$ tests all nonchildren among the nonroots, equivalent to testing grandchildren on a partial code since more distant nonroots have nonempty signatures disjoint from the root signature.

The theorems \texttt{Boundary.liftBudget} and \texttt{Boundary.mergeBudget} prove the unnormalized profile recurrences in budget form. They cover restriction and reconstruction, stronger guarantees than requested and the shared root charge. Equivalence at every budget determines both the minimum and infeasibility. These semantic proofs do not use native evaluation. The supplement also proves the arithmetic step of Lemma~\ref{local} under its branch inequalities.

For terms generated by a leaf and $\att$, \texttt{Rewriting.completeness} proves by induction that each term accepted by the supplied quotient reduces to an accepting representative and then to a base. Lean replays all live representative attachments and final paths. The passage from arbitrary trees to the term and string encodings, the connection of the semantic recurrences to the normalized machine tables including rejection, and the combinatorial gluing and pruning proofs still rely on the written arguments. The formalization is partial.

\paragraph{Data and AI disclosure.}
The supplementary materials contain the tables, paths, Lean sources, verification scripts and test results. ChatGPT was used extensively for the mathematical arguments, literature searches, programming, Lean formalization and writing. Feedback and a verification script attributed to Claude were also used. The computational checks have the scope described above.
\clearpage
\appendix
\section{The 26 fundamental gadgets}
The table lists the 26 inputs. Each row of Appendix~\ref{moves} selects one of these inputs by its gadget identifier. All encodings are rooted. Six replacements preserve order and the others increase it.
\begin{table}[!ht]\centering\small\caption{The 26 distinct constructive input motifs.}\label{gadgettab}
\begin{tabular}{rllr}\toprule Gadget&Class&Input motif&Variants\\\midrule
G01&4&\code{(()())}&2\\
G02&8&\code{((()()))}&1\\
G03&9&\code{(()()())}&10\\
G04&7&\code{(((())()))}&13\\
G05&13&\code{((()()()))}&4\\
G06&11&\code{((((())())))}&3\\
G07&15&\code{((((())))())}&3\\
G08&26&\code{(((()()())))}&1\\
G09&31&\code{((((()()()))))}&9\\
G10&17&\code{((((()())))())}&21\\
G11&16&\code{((((())))(()))}&2\\
G12&22&\code{(((()()))(()))}&3\\
G13&41&\code{((((((()()))))))}&1\\
G14&37&\code{((((((())))())))}&7\\
G15&30&\code{(((((())())))())}&6\\
G16&18&\code{((((()())))(()))}&11\\
G17&39&\code{(((()()()))(()))}&9\\
G18&23&\code{(((()()))((())))}&2\\
G19&24&\code{(((()()))(()()))}&25\\
G20&20&\code{(((()))(()()()))}&8\\
G21&33&\code{(((((((())))()))))}&11\\
G22&32&\code{((((()())))(()()))}&1\\
G23&25&\code{((((())))((()())))}&2\\
G24&27&\code{(((((()))))((()())))}&4\\
G25&40&\code{((((((())))((()())))))}&1\\
G26&34&\code{(((((())())))((()())))}&2\\
\bottomrule\end{tabular}\end{table}
\clearpage
\section{Complete substitution list}\label{moves}
For each row, replace the input of the indicated gadget in Table~\ref{gadgettab} by the output below, identifying the two roots. A pair of parentheses surrounds the sorted list of the encodings of the children. The empty list gives a single vertex. Rules are grouped by input. Their identifiers give the row order of the machine-readable file.
\begingroup\small\centering
\begin{tabular}{@{}p{12mm}p{14mm}p{78mm}@{}}
\toprule Rule & Input & Rooted output \\ \midrule
R012 & G01 & \texttt{(((((()))))())} \\
R038 & G01 & \texttt{((((((())()))))())} \\
R020 & G02 & \texttt{((()())(()()))} \\
R001 & G03 & \texttt{(((()))())} \\
R002 & G03 & \texttt{((()())())} \\
R004 & G03 & \texttt{((())()())} \\
R005 & G03 & \texttt{(()()()())} \\
R006 & G03 & \texttt{(((()()))())} \\
R007 & G03 & \texttt{(((())())())} \\
R009 & G03 & \texttt{((()()())())} \\
R013 & G03 & \texttt{((((())()))())} \\
R021 & G03 & \texttt{(((((()()))))())} \\
R089 & G03 & \texttt{(((((()())))(()()))())} \\
R003 & G04 & \texttt{((())(()))} \\
R008 & G04 & \texttt{(((()))(()))} \\
R010 & G04 & \texttt{((()())(()))} \\
R016 & G04 & \texttt{(((())())(()))} \\
R019 & G04 & \texttt{((()()())(()))} \\
R024 & G04 & \texttt{(((((()))))(()))} \\
R026 & G04 & \texttt{((((())()))(()))} \\
R030 & G04 & \texttt{(((())())((())))} \\
R031 & G04 & \texttt{(((())())(()()))} \\
R058 & G04 & \texttt{(((())())((())()))} \\
R059 & G04 & \texttt{(((())())(()()()))} \\
R069 & G04 & \texttt{(((((()))))((())()))} \\
R077 & G04 & \texttt{((((())()))((())()))} \\
R018 & G05 & \texttt{(((()))(()()))} \\
R022 & G05 & \texttt{(((((())))(())))} \\
R032 & G05 & \texttt{((()()())(()()))} \\
R044 & G05 & \texttt{(((((()))))(()()))} \\
R017 & G06 & \texttt{(((()))((())))} \\
R050 & G06 & \texttt{((((())()))((())))} \\
R105 & G06 & \texttt{((((())()))(((())())))} \\
R015 & G07 & \texttt{(((()()()))())} \\
R039 & G07 & \texttt{(((((()()()))))())} \\
R117 & G07 & \texttt{((((((())()))))(((()))))} \\
R011 & G08 & \texttt{((((((()))))))} \\
R033 & G09 & \texttt{(((((((()())))))))} \\
R047 & G09 & \texttt{((((()()))((()))))} \\
R049 & G09 & \texttt{((((()())))((())))} \\
R065 & G09 & \texttt{(((((())())))((())))} \\
R072 & G09 & \texttt{((((()()())))(()()))} \\
R074 & G09 & \texttt{((((()())))(()()()))} \\
R095 & G09 & \texttt{(((((())())))(()()()))} \\
R099 & G09 & \texttt{(((((()))))(((()()))))} \\
R125 & G09 & \texttt{(((((())())))((((())))))} \\
R014 & G10 & \texttt{((((())))()())} \\
R023 & G10 & \texttt{(((((())))())())} \\
R029 & G10 & \texttt{((((())))(())())} \\
R035 & G10 & \texttt{((((((()()()))))))} \\
\bottomrule
\end{tabular}\par\endgroup
\clearpage
\begingroup\small\centering
\begin{tabular}{@{}p{12mm}p{14mm}p{78mm}@{}}
\toprule Rule & Input & Rooted output \\ \midrule
R036 & G10 & \texttt{((((((()())))))())} \\
R045 & G10 & \texttt{((((()()()))(())))} \\
R048 & G10 & \texttt{((((()()))(()())))} \\
R080 & G10 & \texttt{(((()()()))((()())))} \\
R081 & G10 & \texttt{(((((((((())))()))))))} \\
R096 & G10 & \texttt{(((((())))((()())))())} \\
R097 & G10 & \texttt{(((((())))())(((()))))} \\
R108 & G10 & \texttt{((((())))((()()))(()))} \\
R114 & G10 & \texttt{((((((()())))(()())))())} \\
R115 & G10 & \texttt{((((((()())))))((()())))} \\
R123 & G10 & \texttt{(((((()()))))(((()()))))} \\
R129 & G10 & \texttt{((((()))(()()()))((())))} \\
R134 & G10 & \texttt{((((((())()))))(((()()))))} \\
R143 & G10 & \texttt{(((((())())))((((())))()))} \\
R146 & G10 & \texttt{((((((()())))(()())))((())))} \\
R149 & G10 & \texttt{((((((())))((()()))))((())))} \\
R154 & G10 & \texttt{(((((())))((()())))(((()))))} \\
R042 & G11 & \texttt{(((((())())))(()))} \\
R068 & G11 & \texttt{(((((()))))(((()))))} \\
R041 & G12 & \texttt{(((((()()))))(()))} \\
R061 & G12 & \texttt{((((((())()))))(()))} \\
R121 & G12 & \texttt{(((((()())))(()()))(()))} \\
R034 & G13 & \texttt{(((((((())()))))))} \\
R025 & G14 & \texttt{((((()()))(())))} \\
R054 & G14 & \texttt{(((()()()))((())))} \\
R084 & G14 & \texttt{((((((()())))))((())))} \\
R087 & G14 & \texttt{((((((())))()))((())))} \\
R106 & G14 & \texttt{((((())()))((()()())))} \\
R132 & G14 & \texttt{((((((()())))))(((())())))} \\
R137 & G14 & \texttt{((((((())))()))(((())())))} \\
R067 & G15 & \texttt{(((((()))(()()()))))} \\
R079 & G15 & \texttt{((((()))(()()()))())} \\
R082 & G15 & \texttt{((((((((())))()))))())} \\
R110 & G15 & \texttt{(((((((()())))(()())))))} \\
R142 & G15 & \texttt{(((((()()))))((((())()))))} \\
R148 & G15 & \texttt{((((((())()))))((((())()))))} \\
R027 & G16 & \texttt{((((())))((())))} \\
R028 & G16 & \texttt{((((())))(()()))} \\
R046 & G16 & \texttt{((((()()())))(()))} \\
R052 & G16 & \texttt{((((())))((())()))} \\
R053 & G16 & \texttt{((((())))(()()()))} \\
R073 & G16 & \texttt{((((()())))((())()))} \\
R075 & G16 & \texttt{((((())()))(((()))))} \\
R083 & G16 & \texttt{(((((((())))())))(()))} \\
R094 & G16 & \texttt{(((((())())))((())()))} \\
R102 & G16 & \texttt{((((()()())))((())()))} \\
R130 & G16 & \texttt{(((((((())))())))((())()))} \\
R037 & G17 & \texttt{((((((())())))()))} \\
R062 & G17 & \texttt{(((((()()()))))(()))} \\
R101 & G17 & \texttt{(((((()))))((()()())))} \\
R107 & G17 & \texttt{((((()))(()()()))(()))} \\
R109 & G17 & \texttt{((((((((())))()))))(()))} \\
R116 & G17 & \texttt{((((((())())))((()()))))} \\
R136 & G17 & \texttt{((((((())()))))((()()())))} \\
R138 & G17 & \texttt{(((((()()()))))((((())))))} \\
R156 & G17 & \texttt{((((((())()))))((((()()())))))} \\
\bottomrule
\end{tabular}\par\endgroup
\clearpage
\begingroup\small\centering
\begin{tabular}{@{}p{12mm}p{14mm}p{78mm}@{}}
\toprule Rule & Input & Rooted output \\ \midrule
R055 & G18 & \texttt{(((()()))((()())))} \\
R076 & G18 & \texttt{((((())()))((()())))} \\
R056 & G19 & \texttt{(((()()))((())()))} \\
R057 & G19 & \texttt{(((()()))(()()()))} \\
R063 & G19 & \texttt{(((((()()))))((())))} \\
R064 & G19 & \texttt{(((((()()))))(()()))} \\
R085 & G19 & \texttt{((((((())()))))((())))} \\
R086 & G19 & \texttt{((((((())()))))(()()))} \\
R091 & G19 & \texttt{(((((()()))))((()())))} \\
R092 & G19 & \texttt{(((((()()))))((())()))} \\
R093 & G19 & \texttt{(((((()()))))(()()()))} \\
R118 & G19 & \texttt{((((((())()))))((()())))} \\
R119 & G19 & \texttt{((((((())()))))((())()))} \\
R120 & G19 & \texttt{((((((())()))))(()()()))} \\
R124 & G19 & \texttt{(((((()()))))(((())())))} \\
R135 & G19 & \texttt{((((((())()))))(((())())))} \\
R139 & G19 & \texttt{(((((()())))(()()))((())))} \\
R140 & G19 & \texttt{(((((()())))(()()))(()()))} \\
R141 & G19 & \texttt{(((((()()))))((((()())))))} \\
R147 & G19 & \texttt{((((((())()))))((((()())))))} \\
R151 & G19 & \texttt{(((((()())))(()()))((()())))} \\
R152 & G19 & \texttt{(((((()())))(()()))((())()))} \\
R153 & G19 & \texttt{(((((()())))(()()))(()()()))} \\
R158 & G19 & \texttt{(((((()())))(()()))(((())())))} \\
R159 & G19 & \texttt{(((((()())))(()()))((((()())))))} \\
R161 & G19 & \texttt{((((((())()))))((((()())))(()())))} \\
R162 & G19 & \texttt{(((((()())))(()()))((((()())))(()())))} \\
R040 & G20 & \texttt{(((((()())))(())))} \\
R043 & G20 & \texttt{(((((()))))((())))} \\
R051 & G20 & \texttt{((((())()))(()()))} \\
R060 & G20 & \texttt{((()()())(()()()))} \\
R070 & G20 & \texttt{(((((()))))(()()()))} \\
R078 & G20 & \texttt{((((())()))(()()()))} \\
R098 & G20 & \texttt{(((((()))))((((())))))} \\
R100 & G20 & \texttt{(((((()))))(((())())))} \\
R071 & G21 & \texttt{((((()()())))((())))} \\
R103 & G21 & \texttt{((((()()())))(()()()))} \\
R104 & G21 & \texttt{((((()())))(((())())))} \\
R112 & G21 & \texttt{(((((((())))())))((())))} \\
R113 & G21 & \texttt{(((((((())))())))(()()))} \\
R126 & G21 & \texttt{(((((())())))(((())())))} \\
R127 & G21 & \texttt{(((((()))))(((()()()))))} \\
R128 & G21 & \texttt{((((()()())))(((())())))} \\
R131 & G21 & \texttt{(((((((())))())))(()()()))} \\
R144 & G21 & \texttt{(((((((())))())))((((())))))} \\
R145 & G21 & \texttt{(((((((())))())))(((())())))} \\
R066 & G22 & \texttt{(((((())())))(()()))} \\
R090 & G23 & \texttt{(((((()()))))(((()))))} \\
R150 & G23 & \texttt{(((((()())))(()()))(((()))))} \\
R122 & G24 & \texttt{(((((()()))))((((())))))} \\
R133 & G24 & \texttt{((((((())()))))((((())))))} \\
R155 & G24 & \texttt{((((((())()))))(((((())())))))} \\
R157 & G24 & \texttt{(((((()())))(()()))((((())))))} \\
R088 & G25 & \texttt{((((((()))))((()()))))} \\
R111 & G26 & \texttt{(((((((())))((()()))))))} \\
R160 & G26 & \texttt{(((((()())))(()()))((((())()))))} \\
\bottomrule
\end{tabular}\par\endgroup

\end{document}